\documentclass[11pt,letterpaper]{article}
\usepackage[hmargin=72bp,vmargin=72bp]{geometry}
\usepackage{amsmath,amsthm}
\makeatletter
\providecommand{\IfClassLoadedTF}{\@ifclassloaded}
\makeatother
\IfFileExists{latexml.sty}{\usepackage{latexml}}{\newif\iflatexml}
\iflatexml\else%

\newtheoremstyle{statementstyle}{0pt}{0pt}{\normalfont}{}{}{}{\newline}{%
\Heading{\thmname{#1}\thmnumber{~#2}}{\thmnote{#3}}}
\NewCommandCopy{\Declare}{\newtheorem}
\RenewDocumentCommand{\newtheorem}{s m}{%
  \theoremstyle{statementstyle}
  \AddToHook{env/#2/before}{
  \begin{statementframe}}
    \AddToHook{env/#2/after}{
  \end{statementframe}}
  \IfBooleanTF{#1}{\Declare*{#2}}{\Declare{#2}}%
}
\fi
\newcommand{\PaperTitle}{Counting independent sets in triangle-free and linear hypergraphs}
\newcommand{\PaperAuthor}{Karan Tandon}
\newcommand{\PaperDepartment}{Department of Computer Science}
\newcommand{\PaperUniversity}{Princeton University}
\newcommand{\PaperEmail}{kt4454@cs.princeton.edu}
\newcommand{\PaperDate}{2 January 2027}

\newcommand{\CorrespondingAuthor}{\href{mailto:\PaperEmail}{\PaperAuthor}}
\iflatexml\else%
\usepackage{fix-cm}
\usepackage[T1]{fontenc}
\usepackage{tgpagella}
\usepackage[scale=0.94]{FiraSans}
\usepackage[scale=0.94]{FiraMono}
\usepackage{libertinust1math}
\usepackage[stretch=35]{microtype}
\usepackage{ragged2e}
\newcommand{\HeadingEmphasis}{\sffamily\bfseries}
\AddToHook{begindocument/end}{%
  \fontdimen3\font=1.5\fontdimen3
  \fontdimen4\font=1.5\fontdimen4
}
\AtBeginDocument{%
  \let\Normal\normalsize
  \renewcommand{\normalsize}{\Normal\fontsize{12bp}{16bp}\selectfont}
  \normalsize
  \justifying{}
  \setlength{\emergencystretch}{2em}
  \setlength{\parindent}{15bp}
}

\usepackage{mdframed}
\newlength{\RuleWidth}
\newlength{\StatementInset}
\newcounter{statementnumber}[section]
\renewcommand{\thestatementnumber}{\thesection.\arabic{statementnumber}}
\makeatletter
\newcommand{\AfterHeading}{\@afterindentfalse\@afterheading}
\makeatother
\newmdenv[
  leftline=true,rightline=false,topline=false,bottomline=false,
  linecolor=accent,linewidth=\RuleWidth,
  innerleftmargin=\dimexpr\StatementInset-\RuleWidth\relax,
  innerrightmargin=0pt,innertopmargin=0pt,innerbottommargin=0pt,
  skipabove=12bp,skipbelow=12bp
]{statementframe}
\newcommand{\Heading}[2]{%
  {\sffamily\fontsize{14bp}{20bp}\selectfont
    {\bfseries\color{accent}#1}\hspace{9.1bp}%
  \HeadingEmphasis{}#2}%
}

\renewenvironment{proof}[1][\proofname]{%
  \par\addvspace{12bp}
  \pushQED{\qed}%
  \noindent{\sffamily\bfseries\color{accent}#1.}\par\nobreak%
  \AfterHeading%
}{%
  \popQED\par\addvspace{12bp}
}
\newenvironment{statementblock}[3]{%
  \begin{statementframe}
    \refstepcounter{statementnumber}\label{thm:#2}
    \noindent\hypertarget{result:#2}{}%
    \bookmark[rellevel=1,keeplevel,dest=result:#2]
    {#1 \thestatementnumber\space #3}%
    \Heading{#1~\thestatementnumber}{#3}\par
    \nobreak\vspace{4bp}%
    \AfterHeading%
  }{%
  \end{statementframe}%
}

\newenvironment{namedproof}[3]{%
  \par\addvspace{12bp}
  \pushQED{\qed}
  \noindent\hypertarget{proof:#2}{}\label{proof:#2}%
  {\sffamily\bfseries\hyperlink{result:#2}{#3 of
  #1~\ref*{thm:#2}}.}\par\nobreak%
  \AfterHeading%
}{%
  \popQED\par\addvspace{12bp}
}

\usepackage{xcolor,titlesec,fancyhdr}
\usepackage{tikz}
\usepackage{caption}
\usepackage{xurl}
\usepackage{hyperref}
\usepackage{bookmark}
\definecolor{accent}{HTML}{00605A}
\definecolor{secondaryink}{HTML}{525252}
\definecolor{ink}{HTML}{171717}
\newcommand{\TableLayout}{\centering\captionsetup{position=top}}
\AddToHook{env/table/begin}{\TableLayout}
\AddToHook{env/table*/begin}{\TableLayout}
\AddToHook{env/thebibliography/begin}{\interlinepenalty=10000\relax}
\IfPackageLoadedTF{longtable}{%
  \usepackage{booktabs,colortbl}
  \AddToHook{env/longtable/begin}{\captionsetup{position=top}}
  \setlength{\LTcapwidth}{\textwidth}
  \newenvironment{numericaltable}[3]{%
    \fontsize{10bp}{14bp}\selectfont
    \setlength{\tabcolsep}{0.5em}
    \begin{longtable}[c]{#1}%
      \TableHead{#2}{#3}%
    }{%
    \end{longtable}%
  }
  \newcommand{\TableHead}[2]{%
    \caption{#1}\\
    \toprule
    \rowcolor{accent!8}#2\\
    \midrule
    \endfirsthead%
    \caption[]{#1 (continued)}\\
    \toprule
    \rowcolor{accent!8}#2\\
    \midrule
    \endhead%
    \bottomrule
    \endfoot%
  }
}{}
\hypersetup{pdftitle={\PaperTitle},pdfauthor={\PaperAuthor},
  pdfdisplaydoctitle=true,pdflang=en-US,colorlinks,allcolors=accent,
bookmarksnumbered=true}
\newcommand{\Running}{%
  \ifnum\PreviousTotalPages<8\relax\else
  \ifnum\value{page}>1\relax
  {\sffamily\fontsize{10bp}{14bp}\selectfont\color{secondaryink}%
    \sbox{0}{\FirstMark{2e-left}}%
  \ifdim\wd0>\linewidth\relax Section~\thesection\else\usebox{0}\fi}%
  \fi
  \fi
}
\let\FootnoteSize\footnotesize
\renewcommand{\footnotesize}{\FootnoteSize\fontsize{10bp}{14bp}\selectfont}
\renewcommand{\footnoterule}{%
  \kern-8bp
  {\color{secondaryink}\hrule width 72bp height 0.5bp}%
  \kern\dimexpr8bp-0.5bp\relax
}
\titlespacing*{\section}{0pt}{20bp}{8bp}
\titlespacing*{\subsection}{0pt}{20bp}{8bp}
\titlespacing*{\subsubsection}{0pt}{20bp}{8bp}

\titleformat{\section}
{\sffamily\fontsize{16bp}{20bp}\selectfont\bfseries\raggedright}
{\color{accent}\thesection}{10.4bp}{}
\titleformat{\subsection}
{\sffamily\fontsize{14bp}{20bp}\selectfont\bfseries\raggedright}
{\thesubsection}{9.1bp}{}
\titleformat{\subsubsection}
{\sffamily\fontsize{12bp}{16bp}\selectfont\bfseries\raggedright}
{\thesubsubsection}{7.8bp}{}
\newcommand{\Leaf}{%
  \pgfpathmoveto{\pgfpointxy{0.02}{0.02}}
  \pgfpathquadraticcurveto{\pgfpointxy{0.98}{0.02}}{\pgfpointxy{0.98}{0.98}}
  \pgfpathquadraticcurveto{\pgfpointxy{0.02}{0.98}}{\pgfpointxy{0.02}{0.02}}
  \pgfusepath{fill}
}
\newcommand{\Corner}{%
  \begin{tikzpicture}[x=0.2\Side,y=-0.2\Side]
    \foreach \i in {0,...,4}{
      \foreach \j in {0,...,4}{
        \ifnum\numexpr\i+\j\relax<5
        \pgfmathtruncatemacro{\tone}{100-13*(\i+\j)}
        \begin{scope}[shift={(-1-\i,\j)},
          rotate around={90*(\i+\j):(0.5,0.5)},color=accent!\tone]
          \Leaf
        \end{scope}
        \fi
      }
    }
  \end{tikzpicture}%
}
\newlength{\Side}
\newlength{\Bloom}
\newcommand{\Divider}{%
  \noindent\makebox[\linewidth][s]{%
    \color{accent}\leaders\hrule height 0.75bp\hfill
    \kern8bp
    \raisebox{\dimexpr(0.75bp-\height)/2\relax}[0pt][0pt]{%
      \begin{tikzpicture}[x=0.35355\Bloom,y=0.35355\Bloom]
        \foreach \angle in {45,135,225,315}{
          \begin{scope}[rotate=\angle]
            \Leaf
          \end{scope}
        }
      \end{tikzpicture}%
    }%
    \kern8bp
    \leaders\hrule height 0.75bp\hfill
  }\par
}
\newcommand{\Byline}[2]{%
  \par\addvspace{20bp}
  {\fontsize{13bp}{20bp}\selectfont
  {\color{accent}\bfseries#1}, #2\par}
}
\renewcommand{\maketitle}{%
  \begingroup
  \sffamily\raggedright{}
  {\fontsize{12bp}{16bp}\selectfont\color{secondaryink}\PaperDate%
    \ifdim\Side>0pt\relax
    \hfill
    \raisebox{\dimexpr\fontcharht\font`0-\height\relax}[0pt][0pt]{%
    \Corner}%
    \fi
  \par}
  \addvspace{8bp}
  {\fontsize{22bp}{28bp}\selectfont\bfseries
    \ifdim\Side>0pt\relax
    \addtolength{\linewidth}{-\dimexpr\Side+8bp\relax}
    \setlength{\hsize}{\linewidth}
    \fi
    \setlength{\rightskip}{0pt plus \linewidth}
    \setlength{\parfillskip}{0pt}
  \PaperTitle\par}
  \Byline{\CorrespondingAuthor}
  {\PaperDepartment, \PaperUniversity}
  \endgroup
}
\renewenvironment{abstract}{%
  \par\addvspace{20bp}
  \pdfbookmark[1]{\abstractname}{abstract}
  \noindent{\sffamily
    \fontsize{16bp}{20bp}\selectfont\bfseries
  \color{accent}\abstractname\par}
  \nobreak\vspace{4bp}
  \setlength{\parindent}{0pt}
  \setlength{\parskip}{8bp}
  \ignorespaces%
}{%
  \par\nobreak\vspace{12bp}
  \setlength{\parskip}{0pt}
  \nointerlineskip\Divider%
}
\fi
\iflatexml%
\usepackage{amssymb}
\usepackage{xcolor}
\definecolor{accent}{HTML}{00605A}

\newcommand{\TableHead}[2]{%
  \caption{#1}\\
  \toprule
  #2\\
  \midrule
  \endhead%
  \bottomrule
  \endlastfoot%
}
\usepackage{hyperref}
\title{\PaperTitle}
\author{\CorrespondingAuthor\\\PaperDepartment, \PaperUniversity}
\date{\PaperDate}

\theoremstyle{definition}

\newenvironment{statementblock}[3]{%
  \begin{#1}[#3]\label{thm:#2}%
    \def\End{
  \end{#1}}%
}{\End}

\newenvironment{namedproof}[3]{%
  \begin{proof}[\hypertarget{proof-#2}{\mbox{}}#3 of #1~\ref{thm:#2}]%
  }{
\end{proof}}
\fi
\begin{document}
\iflatexml\else%
\raggedbottom{}
\color{ink}
\fi

\maketitle
\begin{abstract}
  How few independent sets can a triangle-free $k$-uniform hypergraph of average degree at most $d$ have? We determine the second term in the logarithm of this minimum for fixed $k\ge 3$, resolving Conjecture 7.2 of Basu and coauthors. More generally, fix $k\ge 2$ and $\lambda>0$. Write $Z$ for the sum of $\lambda^{|I|}$ over independent sets and let $x$ solve $d x^{k-1}=\log(\lambda/x)$. As $d$ tends to infinity, the infimum of $(\log Z)/n$ over all such hypergraphs on any positive number $n$ of vertices is $x(1+(k-1)\log(\lambda/x)/k)+O_{k,\lambda}(x/\log d)$. A fixed order gives the conjectured precision. Choosing the order adaptively recovers the next constant.

For $k\ge 3$ the same estimate holds for linear hypergraphs even when triangles are allowed. We control the extra cost of simultaneous threats by reserving a random set of vertices and removing the triangles that survive there.

\end{abstract}

\section{What one threatened vertex costs}\label{sec:opening}
Consider a triple with one vertex already selected. Selecting a second
vertex forces us to reject the third. Can we pay for the information lost
on the third vertex without counting the same triple twice?
We charge the triple exactly when two undecided vertices remain.
\[
 \underbrace{1}_{\text{selected}}\quad
 \underbrace{y}_{\text{acting}}\quad
 \underbrace{z}_{\text{pending}}
 \quad\longrightarrow\quad
 \begin{cases}
 (1,1,0)&\text{with probability }1-e^{-y},\\
 (1,0,ze^y)&\text{with probability }e^{-y}.
 \end{cases}
\]
The last weight has mean $z$. Its entropy potential loses exactly
$yz$ in expectation, the product of the two remaining weights.
Triangle-freeness lets us add these bills over the whole hypergraph.

We combine the choice rule of Yu and Zhang~\cite{yu} with the
entropy method of Basu and coauthors~\cite{basu}. For graphs the
corresponding precision at activity one is due to~\cite{buys}.
We first treat triangle-free hypergraphs. The last two sections allow triangles under linearity. We take the hypergraph to have $n\ge1$ vertices and average degree
at most $d$. Write $h(p)=-p\log p-(1-p)\log(1-p)$ with $0\log0=0$.

All logs are natural. A triangle means three distinct vertices and three distinct edges meeting this triple in its three different pairs. Linearity means distinct edges meet in at most one vertex. An independent set contains no full edge. Write \(Z=\sum_I\lambda^{|I|}\) over all independent sets and put

\[ s=k-1,\quad P_d(z)=z(1+\log(\lambda/z))-d z^k/k.\]

Use the continuous value at zero. The unique maximizer \(x\) on \(z\ge0\) solves the equation in the abstract. Substitution gives the main expression there, \(P_d(x)\).

For \(\lambda=1\) set \(X=(\log d/(sd))^{1/s}\). Already at \(X\),

\[ P_d(X)=X\left(\frac{\log d}{k}-\frac{\log\log d}{s}
                    +1+\frac{\log s}{s}\right).\]

This explains the implication for \href{https://arxiv.org/pdf/2612.22631v1\#page=23}{Basu, Dhawan, Li, Liu, Luo, Methuku and Vo, 14 December 2026, Conjecture 7.2}. Their Theorem 1.1 and Appendix A leave a gap in the coefficient of \(\log\log d\). For graphs the precision in the abstract at \(\lambda=1\) already follows from \href{https://arxiv.org/pdf/2503.10002\#page=2}{Buys, van den Heuvel and Kang, Theorem 1 redux}, with better explicit constants.

\subsection{A short proof at the conjectured precision}\label{a-short-proof-at-the-conjectured-precision}

We first prove the conjectured \(O(X)\) accuracy without an adaptive order. Give vertex \(v\) any initial weight \(z_v\ge0\). Process vertices in any order. At a vertex of current weight \(y\), choose it with probability \(p=1-e^{-y}\). A pending vertex is threatened if its selection together with this choice would complete an edge with earlier choices. For each such vertex of current weight \(z\), change its weight to zero if the current vertex is chosen and to \(z/(1-p)\) otherwise. Apply this update just once per threatened vertex. The output is independent, and each pending weight has unchanged conditional mean.

This combines the soft choice in \href{https://arxiv.org/pdf/2610.06499v1\#page=6}{Yu and Zhang, Algorithm 1 and Theorem 1.1, 5 October 2026} with the entropy argument in \href{https://arxiv.org/pdf/2612.22631v1\#page=9}{Basu et al., Section 3, Lemmas 3.2 and 3.3}. Here is the accounting in a form that also works with changing orders. Keep a product for each edge, using the current weights on pending vertices and indicators of selection on processed ones. Remove a product just before processing its penultimate vertex. The conditional expected value of each product cannot increase before removal.

Indeed a step outside the edge can threaten at most one pending factor. Two such threats would require two distinct witnessing edges, each containing the acting vertex and just one of the two future vertices. Together with the product edge this gives a triangle. At a step inside the edge, if the acting vertex is taken, all other weights in the product either stay fixed or fall to zero. If skipped the product vanishes. Thus \(p\le y\) suffices. The argument allows all edge sizes at least two.

Use the vertex potential \(F(z)=-z\log z\), with \(F(0)=0\). The conditional loss at a threatened vertex is

\[ F(z)-(1-p)F(z/(1-p))=z\log(1/(1-p))=zy.\]

Some product being removed this step equals \(zy\), with different witnesses for different threatened vertices. The binary entropy \(h(p)\) pays for the processed vertex since

\[                         h(1-e^{-y})\ge -y\log y.\]

For \(0<y<1\) use \(p\le y\), \(y-p\le y^2/2\) and \(y e^{-y}\ge(y-p)\log(1/y)\), the last by \(y\log(1/y)\le1/e\). For \(y\ge1\) the right side is nonpositive.

The sum of the expected costs of removed products is at most the sum of their initial values. Summing the vertex inequalities therefore gives

\[ \log Z(1)\ge H(I)=\sum_{\text{steps}}\mathbb E h(p)
      \ge -\sum_v z_v\log z_v-\sum_e\prod_{v\in e} z_v .        \tag{1}\]

The equality uses the chain rule. Also in an adaptive order the sequence of choices can be recovered from \(I\) if the next vertex is a deterministic function of the preceding decisions. All trees here are finite. The soft rule may produce very large weights, but no truncation or limiting exchange is needed.

Taking $z_v=X$ in (1) yields
\[
 \frac{\log Z(1)}{n}\ge P_d(X)-X
 = X\left(\frac{\log d}{k}-\frac{\log\log d}{s}
                       +\frac{\log s}{s}\right).
\]
This proves Conjecture~7.2 of~\cite{basu}. To recover the term of
order $X$ we now choose the order as well as the probabilities.

\section{Recovering the constant in the bracket}\label{sec:1}

We use \hyperref[sec:opening]{the edge products in (1)} with an adaptive order.

\begin{statementblock}{Theorem}{activity}{An entropy bound with vertex activities}

Let a finite triangle-free hypergraph have edges of size at least two and give each vertex activity \(0<\lambda_v\le\Lambda\). Write \(Z=\sum_I\prod_{v\in I}\lambda_v\). Put

\[ T=10+2\max(0,\log\Lambda),\quad c=(T+1)(T+3).\]

For \(z>0\) put \(u=\log(\lambda_v/z)\) and define

\[ F_v(z)=
 \begin{cases}
 z(1+u-c/(u+3)),&u>T,\\
 0,&u\le T,
 \end{cases}
 \quad F_v(0)=0 .\]

Then for all initial weights

\[             \log Z\ \ge\ \sum_v F_v(z_v)-\sum_e\prod_{v\in e}z_v .
                                                                  \tag{2}\]

\end{statementblock}

\begin{namedproof}{Theorem}{activity}{Proof}

Process a vertex of \textbf{smallest} \(u\) among the positive weights, breaking ties deterministically. At weight \(y\) with parameter \(u>T\) put

\[       \rho=\frac c{(u+2)(u+3)},\quad p=y(1-\rho).\]

At \(u\le T\) process without selecting. Zero weights can be left to the end and skipped. Use the same weight updates. Here \(0<\rho<1\) and \(y\le e^{-u/2}\le \rho^2/2\) in the positive probability case. For the latter bound use \(c\ge143\), check at \(u=10\), and note that \(e^{-u/2}(u+2)^2(u+3)^2\) decreases thereafter.

At the acting vertex,

\[ h(p)+p\log\lambda_v
 \ge p(1+\log(\lambda_v/p))-p^2
 \ge y(1+u)-y\rho(1+u)-y^2\ge F_v(y).\]

At a threatened positive weight \(z\) with parameter \(t\) we have \(t\ge u\). Let \(H=-\log(1-p)\le p+p^2<1/2\). The loss in conditional mean of its potential divided by \(z\) is the decrease of the bracket from \(t\) to \(t-H\). Its derivative above \(T\) on this interval is at most

\[ 1+\frac c{(u+3-H)^2}\le 1+\rho ,\]

since \((u+5/2)^2\ge(u+2)(u+3)\). The bracket is continuous at \(T\) and zero below. Thus the loss divided by \(z\) is at most

\[ H(1+\rho)\le y(1-\rho^2)+2y^2\le y.\]

This is the precise reason for the order. The acting vertex reduces its selection probability by enough to pay the derivative at every threatened vertex. Skips below the cutoff have zero cost everywhere.

Since \(p\le y\), the same product argument applies. Now use \(\log Z\ge H(I)+\sum_v\Pr(v\in I)\log\lambda_v\), by Jensen or relative entropy. This proves (2). Taking uniform activity \(\lambda\) and all weights \(x\) gives the first lower bound in the abstract, since \(\log(\lambda/x)\sim(\log d)/s\).\end{namedproof}

\section{A matching upper example}

The random construction of \href{https://arxiv.org/pdf/2612.22631v1\#page=27}{Basu et al., Appendix A} also gives the upper bound at this precision. For fixed \(d>1\) and \(0<d'<d\) take \(N\) vertices and include each \(k\)-set independently with probability \(d'/\binom{N-1}{k-1}\), with \(N\) tending to infinity. The expected contribution of size \(j=Nu\) to \(Z\) is at most \[
\binom Nj \lambda^j \exp\left(-d'\binom jk/\binom{N-1}{k-1}\right)
        \le \exp\big(N P_{d'}(u)+O_k(d')\big)
\] uniformly in \(j\), by the elementary binomial bound and expanding the falling factorials. Summing costs a factor \(N+1\).

The average degree is at most \(d\) with probability tending to one by the variance bound for the number of edges. The expected number of Berge cycles of length two or three is bounded for fixed \(k,d'\). A cycle of length \(j\) has \(j\) distinct connecting vertices in \(j\) distinct edges and at most \(j(k-1)\) vertices in all. Its occurrence probability is \(O_{k,d'}(N^{-j(k-1)})\). Thus we can require at most \(\sqrt N\) such cycles and \(Z\le2\mathbb E Z\) simultaneously with the degree condition.

Delete one edge per such cycle. This leaves a linear triangle-free hypergraph. Deleting an edge increases \(Z\) by a factor at most \(1+\lambda\), by forgetting a fixed vertex of the edge for all newly admitted independent sets. Let \(N\to\infty\) and then \(d'\uparrow d\). This gives \(\inf n^{-1}\log Z\le P_d(x)\) even under the additional restriction of linearity. It does not give a sharp example at every order.

\section{When one choice threatens two vertices}
\begin{statementblock}{Theorem}{linear}{Linear hypergraphs}
Fix $k=s+1\ge3$ and $\lambda>0$. For linear $k$-uniform hypergraphs
of average degree at most $d$, allowing triangles,
\[
 P_d(x)-O_{s,\lambda}(x/\log d)\le\inf\frac{\log Z}{n}\le P_d(x)
 \qquad(d\to\infty).
\]
The infimum ranges over all positive orders.
\end{statementblock}

The construction above proves the upper bound. To see what fails in
the lower bound, suppose two pending vertices on an edge are both
threatened by the same coin of success probability $p$. Either both
weights vanish or both are divided by $1-p$. The expected product
grows by a factor $1/(1-p)$. Linearity does not rule this out.

We first bound how often two vertices can be threatened together.
This gives the theorem with an extra $(\log\log d)^2$ in the error
and shows that a near-minimizer has few exceptional degrees. We can
then reserve a small random set of vertices, destroy its surviving
triangles and finish with the triangle-free bound (2).

\subsection{A local stopping rule}
Let $D_i$ be the original degrees. Delete vertices with $D_i>d^2$
and all their incident edges. There are at most $n/d$ such vertices.
Fix an induced subgraph of the remainder and an ordered list of early
vertices. All other retained vertices are late. Set
\[
 L=(\log d)/s,\qquad A=100(s+1),\qquad a=L^{-A},\quad\eta=L^{-16}.
\]
Neighbors share an edge. Keep these distances fixed throughout.
Every fixed-radius ball has $d^{O_s(1)}$ vertices.

Process only the early vertices. An active pending vertex has positive
weight $z_i$, initially $0<y_i\le a$. A step at $w$ takes it with
probability $p=z_w$. Determine threats before tossing the coin. An
active pending $i$ is threatened if some edge consists of $i,w$ and
already selected vertices. For each such $i$ add $-\log(1-p)$ to
$H_i$, and for each pair of them add $p$ to $J_{ij}$. Start costs
at zero and retain past costs. On success set all threatened weights
to zero. On failure divide them by $1-p$. Then simultaneously reset
to zero each positive pending weight $z_i$ for which
\[
 H_i>\log(a/y_i)\quad\text{or}\quad
 J_{uv}\ge\eta\text{ for some distinct }u,v
 \text{ within distance four of }i .
\]
A zero weight stays zero. Distinguish a reset from an ordinary
hit by the coin. While active, $z_i=y_i e^{H_i}$. Thus every acting
weight is at most $a$, even though an update before reset can
reach $2a$. Pending weights are supermartingales. These choices
avoid every entirely early edge.

\subsection{Paying for simultaneous threats}
For a target $i$, list every edge through $i$ whose other $s$ sites
are early and precede $i$, placing all late vertices last.
Call the last of those sites the trigger. A term is the product on
the $s$ sites, with processing replacing weights by selection
indicators. Freeze the term just before its trigger acts,
including that trigger's weight. Let $Y_i$ be the sum of these
terms and $\mu_i$ its initial value. Thus $H_i\le(1+2a)Y_i$,
since each charge uses a frozen term.

For two targets $i,j$, list pairs of distinct witnessing edges
with the same trigger $w$ preceding both targets. The edges meet
only at $w$. Use the product on the union excluding both targets,
freezing it just before $w$. This list sum bounds $J_{ij}$. Each
site occurs in $O_s(1)$ terms. On the first side it determines
the edge with $i$, each of at most $s$ triggers determines the
edge with $j$, and the reverse count is identical. The second
edge supplies $s-1\ge1$ extra sites, so the initial sum is at most
$s a\mu_i$. All sites in the pair list are within distance three
of $i$ through $w$ and $j$.

\begin{statementblock}{Lemma}{risk}{Stopped lists}
Suppose $\mu_i\le 2L$ for all targets. A fixed pair reaches
$\eta$ with probability at most $e^{-L^2}$.
For a single target the probability that $Y_i$ reaches $B$
while tracking it, including the step of deactivation, is at most
$e^{-L^2}$ if $\mu_i+\log L\le B\le 3L$.
\end{statementblock}

\begin{namedproof}{Lemma}{risk}{Proof}
Stop when a target first becomes inactive or before it acts,
including the cost of the crossing step. Take an ordered collection
of $h=\lceil L^5\rceil$ terms disjoint in all their sites. Multiply
their current product by the credit
\[
 \exp\left(2\sum_{\{u,v\}\subseteq F}(\eta-J_{uv})
                       +8sh a\,|F|\right),                 \tag{3}
\]
where $F$ consists of the pending factors in unfrozen terms. The corrected
product has nonincreasing conditional mean.

Freezing drops nonnegative credit. At an outside step let
$r$ factors be threatened. If $r>0$, the uncorrected mean multiplier
before resets is $(1-p)^{1-r}$. Its logarithm is at most
$2p\binom r2$, paid by the pair credit. For $r=0$ nothing changes.
At an inside step only success contributes. Its probability cancels
the acting weight and the other factors inflate by at most
$(1-a)^{-2sh}$. Removing the acting site releases enough count
credit. Pair credits were nonnegative before the step and decreases
on the remaining pairs can only help. Resets cannot increase a product.

Sum over disjoint collections. For either list write $Y$ for its
sum and use $B=\eta$ for a pair. The initial corrected sum is at most
$\exp(O_s(h^2(\eta+a)))Y(0)^h$. At a crossing each term is at most
$2a$, including those already frozen. Choosing one term excludes
only $O_s(1)$ others. The sum is therefore at least
\[
 e^{-O_s(h^2a)}(B-O_s(ha))^h,
\]
since a joint cost can overshoot by at most $a$. The ratio of the
initial bound to this lower bound is at most $e^{-L^2}$ for large $L$.
Indeed $h^2a=o(\eta)$, and either $Y(0)\le2saL$ for a pair or
$Y(0)/B\le1-\log L/(3L)$ for a single target. Stopping also at
the first crossing proves the claim.
\end{namedproof}

For a single product of $m=O_s(1)$ factors use $8ma$ in place
of $8sha$ in (3). Its expected value is at most $1+O_s(\eta+a)$
times its initial value if an active target monitors every pending
pair and we kill the product when monitoring fails. The argument
needs small acting probabilities, even if one late weight has a
larger cap.

\subsection{Why a near-minimizer has few exceptional degrees}
Put $b_i=\max(D_i,d/\log^2 d)$ and $L_i=(\log b_i)/s$.
First process all retained sites in nonincreasing order of $b_i$ with
\[
 y_i=\left(\frac{L_i-(A+10)\log L_i}{b_i}\right)^{1/s}.
\]
Earlier weights are initially smaller or equal, so
$\mu_i\le b_i y_i^s=L_i-(A+10)\log L_i$. Since
$L-O_s(\log L)\le L_i\le2L$, the cap $\log(a/y_i)$ is at least
$L_i-(A+3)\log L_i$ for large $L$. Apply the lemma at
$B=L_i-(A+5)\log L_i$. Using $H_i\le(1+2a)Y_i$ and taking a union
over the pairs in the ball gives reset probability at most $e^{-L^2/2}$.

Write $F(z)=z(1+\log(\lambda/z))$, continuously zero at zero.
The acting vertex loses at most $p^2$ when we replace its potential
by $h(p)+p\log\lambda$, with $\mathbb E p^2\le a y_i$.
A reset costs at most $\lambda$. A threatened site loses
$-z_i\log(1-p)\le (1+2a)z_i p$ in conditional mean before resets.
This last product is the edge product just before the penultimate
step, including earlier indicators. Until then the last vertex
monitors every pair on the edge. Thus (3) bounds the expected
charge by $(1+O_s(\eta+a))\prod_{j\in e}y_j$.

Let $P^*(b)=P_b(x(b))$ with $x(b)$ the maximizer, so $x=x(d)$.
Entropy as in (2), followed by the arithmetic-geometric mean
inequality on each edge, yields, with sums over retained vertices,
\[
 \log Z\ge \sum_i P_{b_i}(y_i)-O_{s,\lambda}(nx/L^2).
\]
Indeed $\sum_e\prod_{i\in e}y_i\le\sum_i b_i y_i^k/k$,
$b_i y_i^s\le2L$ and $y_i=O_s(x L^{2/s})$.

Since $b x(b)^s=(\log b)/s+O_{s,\lambda}(\log\log b)$, we have
$y_i/x(b_i)=1+O_{s,\lambda}(\log L/L)$. The first derivative vanishes
at the optimum and $-P_b''(z)=1/z+s b z^{s-1}$, so the relative
loss is $O_{s,\lambda}((\log L/L)^2)$. Each omitted high-degree site
has $P^*(b_i)\le P^*(d)=O(xL)$. Restoring these terms gives
\[
 \log Z\ge (1-O_{s,\lambda}((\log L/L)^2))\sum_{i=1}^n P^*(b_i)
                   -O_{s,\lambda}(nx/L^2).                   \tag{4}
\]
Testing $x$ in every term already gives the claimed weaker estimate.

\section{Recovering the sharp error}
Write $\rho=L^{-1/4}$ and $\xi=1/100$. We may assume
\[
 \sum_i \big(P^*(b_i)-P_{b_i}(x)\big)
              =O_{s,\lambda}(nx(\log L)^2/L).                \tag{5}
\]
Indeed (4) gives at least
$(1-O_{s,\lambda}((\log L/L)^2))\sum_i P^*(b_i)-O(nx/L^2)$.
Also $\sum_i P_{b_i}(x)\ge nP_d(x)-O(nx/L)$.
If (5) fails with a sufficiently large constant this proves
the desired bound already.

In particular, for $\rho/8\le r\le 1/2$,
\[
 \sum_{|D_i-d|\ge rd}(1+D_i/d)
               =O_{s,\lambda}(n(\log L)^2/(Lr)^2).           \tag{6}
\]
To see this use
$(P^*)''(t)=x(t)^{2s+1}/(1+s t x(t)^s)$,
of order $xL/d^2$ on $[d/2,2d]$, and continue by convexity
outside. The expression in (5) is exactly the tangent gap at $d$.

\subsection{Randomly reserving vertices}

Give site $i$ the initial weight
\[
     y_i=x\big(\max(D_i,(1-\rho/8)d)\big).
\]
Thus $y_i\le 2x$. Discard vertices of degree above $d^2$.
Mark each remaining vertex late independently with probability
$\rho$. Discard late vertices of degree above $(1+\xi/10)d$.
Restrict to the induced hypergraph. These discards cost in
expectation at most $O(nx/L)$ in initial vertex potential
$F(z)=z(1+\log(\lambda/z))$, by the degree sum and (6)
since $\rho(\log L)^2=o(1)$.

Fix ties before marking. Process only the early vertices, in
decreasing order of $D_i$.
A target list at $v$ uses just edges where every other site is
early, retained and processed before $v$, with all early sites
preceding all late ones. Write $\mu_v$ for its initial sum of
products on these other sites. For every realization of the
marks $\mu_v\le 2L$ eventually. Indeed at early vertices
$\mu_v\le D_v y_v^s\le 2L$ by the order and $D_v\le d^2$.
At late vertices use the degree cap and the largest initial
weight.

Use the same local stopping rule, with the retained graph fixed
after marking. An edge through a late target contributes to its
list only when all its other vertices are retained and early.
The stopped-list lemma applies conditionally on the marks.
In particular the probability of a pair reset at any given site
is at most $d^{O_s(1)}e^{-L^2}$.

\subsection{Cost caps at typical sites}
For an early vertex, or a late vertex with
$D_v\le(1+\rho/8)d$, except with probability $e^{-\Omega(L^2)}$
its weight is never reset by the cost cap. Moreover at the
end a positive weight at such a late vertex has
$\log(\lambda/z_v)\ge \rho L/4$ outside that exception.
Indeed condition on its own mark. The mean of $\mu_v$
for early sites is at most
$(1-\rho)^s D_v y_v^s\le(1-\rho)\log(\lambda/y_v)$.
For the stated late sites use the upper bound
$(1-\rho)^s(1+\rho/8)d\,x((1-\rho/8)d)^s$,
at most $(1-\rho)L$ eventually. The summands use disjoint
other vertices and are bounded by $(2x)^s$. Bernstein's
inequality gives fluctuations above the mean by $\rho L/8$
with probability below $e^{-L^2}$.
Apply the stopped-list lemma with threshold
$\log(\lambda/y_v)-\rho L/2$. The initial sum is below
this by at least $\rho L/4$ on the stated good marks, so
the lemma bounds the crossing probability by $e^{-L^2}$.
The frozen sum controls the hazard up to factor $1+2a$.
This proves both assertions.

The costs of resets in these estimates are negligible since
$F$ is bounded above. For the remaining late vertices,
$D_v>(1+\rho/8)d$, their expected cost of a reset at
the weight cap conditional on the marks is $O(x\log L)$.
Indeed a simultaneous hit costs nothing. On a positive-weight
cap event $C$, the weight $z$ just before reset lies in $[a,2a]$.
Optional stopping gives $\mathbb E[z\,\mathbf1_C]\le y_v$.
The same bound on expected cost covers the penalty
$z_v c/(\log(\lambda/z_v)+3)$ in (2) at surviving weights.
By (6) their combined contribution is $o(nx/L)$, since
$\rho L/(\log L)^3\to\infty$. For the other late vertices,
the expected penalty in (2) is $O(nx/L)$ in total by the typical-site estimate
and $\mathbb E[z_v\mid\text{marks}]\le y_v$, since the
probability of being late is at most $\rho$.

\subsection{Very small surviving weights}

Discard surviving late sites with $z_v<e^{-3\xi L}$.
We show they cost $O(nx/L)$ in expected $F$. By (6) we may
discard all late sites with $|D_v-d|>\xi d/10$ for this cost,
as well as those sharing edges with vertices of degree above
$(1+\xi/10)d$ in more than $\xi d/10$ incident edges.
Indeed the number of the latter is bounded by a constant
times the sum of such high degrees divided by $d$.
Use $F(z_v)\le O(L)z_v$ for positive surviving weights
since they are at least $y_v$.

For a remaining late $v$, conditional on this mark, $\mu_v$
has mean at least
\[
 (1-\rho)^s(1-\xi/5)d\,x((1+\xi/10)d)^s
              \ge (1-\xi/2)L.
\]
Indeed count only edges through vertices below the high degree
threshold. The same Bernstein estimate gives
$\mu_v\ge(1-\xi)L$ except with probability below $e^{-L^2}$.

For this calculation only, let $v$ track hits up to cost $3L$
instead of its usual cap. It never acts, so its possibly large
weight never increases a hit probability. Use the same uniforms in both runs.
Until a joint crossing involving $v$, all other decisions coincide,
even if the original $v$ has already stopped. Its own weights need
agree only on paths of positive original survival. Use this auxiliary calculation only up
to an exception of probability $e^{-\Omega(L^2)}$ in either
run where any pair cost involving $v$ reaches $\eta$.
Indeed no other reset rule sees the extra tracking until that
event. The stopped-list lemma still applies. Both sides of a
joint term use only early sites, and the extra weight of $v$
does not occur in that proof. For $v$ itself the individual
reset at $3L$ is exceptional by the same single-target test
at threshold $5L/2$ since $\mu_v\le2L$. All exceptional costs
below are negligible even with factors $e^{O_s(L)}$.

In this auxiliary process let $Y$ be the final sum of all
single-target products for $v$, frozen just before the last
site with its weight included. Conditional on the marks,
\[
 \mathbb E[z_v(Y-\mu_v)^2]
    \le O_s((\eta+a)L^2)y_v+
          e^{O_s(L)}\Pr(\mathcal B\mid\text{marks}),        \tag{7}
\]
where $\mathcal B$ is a reset of $v$ or of any early site
appearing in this list. Its joint probability conditional only
on $v$ being late is $e^{-\Omega(L^2)}$ by the pair and early-site bounds.

More explicitly, condition on the marks and write $Z_v$ for the
auxiliary final weight. The three estimates needed are
\[
\begin{aligned}
\mathbb E Z_v&\le y_v,\\
\mathbb E[Z_vY]&\ge y_v\mu_v-e^{O_s(L)}\Pr(\mathcal B\mid\text{marks}),\\
\mathbb E[Z_vY^2]&\le(1+O_s(\eta+a))y_v(\mu_v^2+a\mu_v).
\end{aligned}
\]
For the middle inequality, a single term times $z_v$ has conditional
expectation at least its initial product apart from the reset
error. Before freezing, a required site cannot also threaten
another site of the same edge by linearity and because the
penultimate site has not acted yet. Outside steps can only
increase the product in conditional mean before resets, since
the multiplier for $r>0$ simultaneous threats is $(1-p)^{1-r}$.
Only one suppression per site can cost anything. After freezing,
only $z_v$ evolves, by a mean preserving update until reset.
All weights are at most $e^{O(L)}$ and there are $O_s(d^2)$
sites in the list, so the total loss in these comparisons is
bounded by the stated reset term. For two distinct terms times
$z_v$, use (3) with $z_v$
included as a pending factor to the end. The two backward
sets are disjoint. All pair costs used are controlled while
$v$ is active, and resetting $v$ kills the product. Thus the
upper factor on the initial product is $1+O_s(\eta+a)$.
A diagonal term is at most $a$ times a single term, for
which the same upper bound holds. This proves (7) by
expansion using $\mathbb E z_v\le y_v$.

On a path with positive original weight below $e^{-3\xi L}$,
outside the coupling exception the two weights agree and
$Y\le H_v=\log(z_v/y_v)\le(1-2\xi)L$.
In fact on such a path every frozen term contributes its
weight to a potential hit and $-\log(1-p)\ge p$.
Therefore (7) bounds the expected discarded weight by
$O_s((\eta+a)y_v)+e^{-\Omega(L^2)}$ conditional on the late
mark, enough even after multiplying by $O(L)$.

\subsection{Removing the few residual triangles}

After the early decisions keep an edge as a constraint on
the remaining late sites if all its early sites were taken
and all its late sites survived. Edges entirely early have
been avoided. No singleton remains since its vertex would
have been hit. The resulting hypergraph is linear.

Delete one site per residual triangle. Each such triangle
comes from three original edges meeting pairwise in distinct
late sites. There are $O_s(nd^2)$ possibilities by choosing
one such site, its two edges, and two other connecting sites
which determine the third edge by linearity. The three edges
use $3s$ distinct vertices altogether. The expected product
of selection indicators on their early sites and final weights
on their late sites is at most $(1+O_s(\eta+a))(2x)^{3s}$.
Indeed apply the corrected product as in (3), now on the
entire union. Every pair of pending factors is within distance
four of a connecting site which must stay active for the
product to survive. At internal steps conditional selection
equals the acting weight. Resets and hits on required sites
may only reduce the product relative to the corrected bound.
On occurrence each late factor is at least $e^{-3\xi L}$.
Thus the expected number deleted is
\[
         O_s(nd^2 x^{3s}e^{9s\xi L})=o(nx/L)
\]
since $s\ge2$. Each loss in $F$ is bounded.

Finally apply (2) on this triangle-free residual with the
surviving weights as trial values. To verify the accounting,
condition on the marks. Use the early random choices followed
by the Gibbs distribution on the residual, leaving all discarded
sites absent. Entropy splits by the chain rule since the early
decisions are determined by the independent set. The expected
entropy plus expected log activity is at most the original
$\log Z$. Each edge costs at most
$(1+O_s(\eta+a))\prod_{i\in e}y_i$ in expectation. An edge with
at most one late vertex is charged at the penultimate step
using (3) as in the proof of (4), including a possible threat to a late vertex. For two
or more late sites use the corrected product up to the end
to bound its cost in (2), killing it if a pending factor is
reset. Any remaining factor controls the required pair costs
by the distance-four rule.

Averaging now over the marks and using all the preceding loss
bounds gives
\[
 \log Z\ge\sum_i F(y_i)-\sum_e\prod_{i\in e} y_i-O_{s,\lambda}(nx/L)
    \ge \sum_i P_{D_i}(y_i)-O_{s,\lambda}(nx/L).
\]
Here the total uncorrected edge charge is $O(nxL)$ and early
binary entropy errors cost $O(anx)$. Since $y_i$ lies between
$x$ and $x(D_i)$, concavity gives $P_{D_i}(y_i)\ge P_{D_i}(x)$.
The average degree bound finishes the proof.

\section*{Contributions and review}
The author directed the research and contributed ideas that shaped the proof strategy.
OpenAI agents developed the arguments, checked them against prior work and drafted the manuscript.
Independent human review and formal verification are pending.

\raggedright{}
\bibliographystyle{alphaurl}
\bibliography{references}
\end{document}